\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Calibrated verifier refinement paradox and commitment resolution in prover-verifier games},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91A10, 91A65, 91A80, 62B10, 68T01},
  pdfkeywords={prover-verifier games, calibration, value of information, Blackwell comparison, scalable oversight}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{c11_acc_c}{\tfrac{77}{100}}{%
  \ifstrequal{#1}{c11_acc_f}{\tfrac{133}{200}}{%
  \ifstrequal{#1}{c11_direct}{-\tfrac{13466413231}{470234792400}}{%
  \ifstrequal{#1}{c11_drop}{\tfrac{21}{200}}{%
  \ifstrequal{#1}{c11_drop_dec}{0.105}{%
  \ifstrequal{#1}{c11_margin_0}{\tfrac{29890863}{15674493080}}{%
  \ifstrequal{#1}{c11_margin_1}{\tfrac{11338374923}{5701286863800}}{%
  \ifstrequal{#1}{c12_acc_c}{\tfrac{311}{400}}{%
  \ifstrequal{#1}{c12_acc_f}{\tfrac{663}{1000}}{%
  \ifstrequal{#1}{c12_brier_c}{\tfrac{1415}{8398}}{%
  \ifstrequal{#1}{c12_brier_f}{\tfrac{19471}{99400}}{%
  \ifstrequal{#1}{c12_direct}{-\tfrac{176714}{3933375}}{%
  \ifstrequal{#1}{c12_drop}{\tfrac{229}{2000}}{%
  \ifstrequal{#1}{c12_drop_dec}{0.1145}{%
  \ifstrequal{#1}{c12_help_c}{\tfrac{2784}{4199}}{%
  \ifstrequal{#1}{c12_help_f}{\tfrac{30229}{49700}}{%
  \ifstrequal{#1}{c12_log_c}{0.516357}{%
  \ifstrequal{#1}{c12_log_f}{0.552933}{%
  \ifstrequal{#1}{c12_margin_0}{\tfrac{49}{77125}}{%
  \ifstrequal{#1}{c12_margin_1}{\tfrac{271}{911200}}{%
  \ifstrequal{#1}{c12_margin_2}{\tfrac{48}{78943}}{%
  \ifstrequal{#1}{c12_sneak_c}{\tfrac{1415}{4199}}{%
  \ifstrequal{#1}{c12_sneak_f}{\tfrac{19471}{49700}}{%
  \ifstrequal{#1}{c15_marg_bad}{\tfrac{1}{10}}{%
  \ifstrequal{#1}{c15_marg_c}{\tfrac{3}{10}}{%
  \ifstrequal{#1}{c15_marg_good}{\tfrac{3}{10}}{%
  \ifstrequal{#1}{c15_pay_bad}{\tfrac{3}{5}}{%
  \ifstrequal{#1}{c15_pay_c}{\tfrac{7}{10}}{%
  \ifstrequal{#1}{c5_acc_c}{\tfrac{5}{6}}{%
  \ifstrequal{#1}{c5_acc_f}{\tfrac{37}{48}}{%
  \ifstrequal{#1}{c5_brier_c}{\tfrac{1}{8}}{%
  \ifstrequal{#1}{c5_brier_f}{\tfrac{31}{228}}{%
  \ifstrequal{#1}{c5_gain_c}{-\tfrac{39}{551}}{%
  \ifstrequal{#1}{c5_gain_f}{\tfrac{185}{4728}}{%
  \ifstrequal{#1}{c5_help_c}{\tfrac{3}{4}}{%
  \ifstrequal{#1}{c5_help_f}{\tfrac{83}{114}}{%
  \ifstrequal{#1}{c5_log_c}{0.374891}{%
  \ifstrequal{#1}{c5_log_f}{0.403696}{%
  \ifstrequal{#1}{c5_sneak_c}{\tfrac{1}{4}}{%
  \ifstrequal{#1}{c5_sneak_f}{\tfrac{31}{114}}{%
  \ifstrequal{#1}{c6_acc_c}{\tfrac{29}{40}}{%
  \ifstrequal{#1}{c6_acc_f}{\tfrac{7}{10}}{%
  \ifstrequal{#1}{c6_brier_c}{\tfrac{1091}{6160}}{%
  \ifstrequal{#1}{c6_brier_f}{\tfrac{13}{72}}{%
  \ifstrequal{#1}{c6_gain_c}{-\tfrac{1}{616}}{%
  \ifstrequal{#1}{c6_gain_f}{\tfrac{1}{90}}{%
  \ifstrequal{#1}{c6_help_c}{\tfrac{1989}{3080}}{%
  \ifstrequal{#1}{c6_help_f}{\tfrac{23}{36}}{%
  \ifstrequal{#1}{c6_log_c}{0.527635}{%
  \ifstrequal{#1}{c6_log_f}{0.538653}{%
  \ifstrequal{#1}{c6_sneak_c}{\tfrac{1091}{3080}}{%
  \ifstrequal{#1}{c6_sneak_f}{\tfrac{13}{36}}{%
  \ifstrequal{#1}{k4_hi}{0.10355340}{%
  \ifstrequal{#1}{k4_lo}{0.10355339}{%
  \ifstrequal{#1}{phi5_hi}{0.09016995}{%
  \ifstrequal{#1}{phi5_lo}{0.09016994}{%
  \ifstrequal{#1}{tstar}{0.4721}{%
  \ifstrequal{#1}{u0}{0.2917}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{c11_F}{(\tfrac{8}{25},\,\tfrac{7}{20},\,\tfrac{33}{100})}{%
  \ifstrequal{#1}{c11_P}{(\tfrac{11}{100},\,\tfrac{177}{200},\,\tfrac{1}{200})}{%
  \ifstrequal{#1}{c11_Pc}{(\tfrac{11}{100},\,\tfrac{89}{100})}{%
  \ifstrequal{#1}{c11_R}{(\tfrac{21}{100},\,\tfrac{23}{40},\,\tfrac{43}{200})}{%
  \ifstrequal{#1}{c11_q}{(\tfrac{13}{20},\,\tfrac{34999}{100000},\,\tfrac{1}{100000})}{%
  \ifstrequal{#1}{c11_qc}{(\tfrac{13}{20},\,\tfrac{7}{20})}{%
  \ifstrequal{#1}{c12_Pc}{(\tfrac{21}{200},\,\tfrac{179}{200})}{%
  \ifstrequal{#1}{c12_q}{(\tfrac{33}{50},\,\tfrac{17}{50},\,0)}{%
  \ifstrequal{#1}{c12_qc}{(\tfrac{33}{50},\,\tfrac{17}{50})}{%
  \ifstrequal{#1}{c12_row0}{(\tfrac{21}{200},\,\tfrac{447}{500},\,\tfrac{1}{1000})}{%
  \ifstrequal{#1}{c12_row1}{(\tfrac{39}{250},\,\tfrac{183}{250},\,\tfrac{14}{125})}{%
  \ifstrequal{#1}{c12_row2}{(\tfrac{227}{1000},\,\tfrac{11}{20},\,\tfrac{223}{1000})}{%
  \ifstrequal{#1}{c12_row3}{(\tfrac{167}{500},\,\tfrac{17}{50},\,\tfrac{163}{500})}{%
  \ifstrequal{#1}{c15_P0}{(0,\,\tfrac{3}{5},\,\tfrac{2}{5})}{%
  \ifstrequal{#1}{c15_P1}{(\tfrac{3}{10},\,\tfrac{1}{5},\,\tfrac{1}{2})}{%
  \ifstrequal{#1}{c15_Pc0}{(0,\,1)}{%
  \ifstrequal{#1}{c15_Pc1}{(\tfrac{3}{10},\,\tfrac{7}{10})}{%
  \ifstrequal{#1}{c15_q}{(\tfrac{2}{5},\,\tfrac{3}{10},\,\tfrac{3}{10})}{%
  \ifstrequal{#1}{c15_qc}{(\tfrac{2}{5},\,\tfrac{3}{5})}{%
  \ifstrequal{#1}{c5_P0}{(0,\,\tfrac{49}{50},\,\tfrac{1}{50})}{%
  \ifstrequal{#1}{c5_P1}{(\tfrac{1}{8},\,\tfrac{1}{3},\,\tfrac{13}{24})}{%
  \ifstrequal{#1}{c5_Pc1}{(\tfrac{1}{8},\,\tfrac{7}{8})}{%
  \ifstrequal{#1}{c5_Q}{(\tfrac{2}{3},\,\tfrac{1}{3},\,0)}{%
  \ifstrequal{#1}{c5_Qc}{(\tfrac{2}{3},\,\tfrac{1}{3})}{%
  \ifstrequal{#1}{c5_rep_c}{(0,\,\tfrac{3}{4})}{%
  \ifstrequal{#1}{c5_rep_f}{(\tfrac{3}{19},\,\tfrac{1}{2},\,1)}{%
  \ifstrequal{#1}{c6_Q0}{(\tfrac{1}{20},\,\tfrac{3}{10},\,\tfrac{7}{20},\,\tfrac{3}{10})}{%
  \ifstrequal{#1}{c6_Q0c}{(\tfrac{1}{20},\,\tfrac{3}{10},\,\tfrac{13}{20})}{%
  \ifstrequal{#1}{c6_Q1}{(\tfrac{1}{10},\,\tfrac{2}{5},\,\tfrac{2}{5},\,\tfrac{1}{10})}{%
  \ifstrequal{#1}{c6_Q1c}{(\tfrac{1}{10},\,\tfrac{2}{5},\,\tfrac{1}{2})}{%
  \ifstrequal{#1}{c6_p}{(\tfrac{1}{2},\,\tfrac{1}{20},\,\tfrac{2}{5},\,\tfrac{1}{20})}{%
  \ifstrequal{#1}{c6_pc}{(\tfrac{1}{2},\,\tfrac{1}{20},\,\tfrac{9}{20})}{%
  \textbf{[MISSING TABLE: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Calibrated verifier refinement paradox...]{Calibrated verifier refinement paradox and commitment resolution in prover-verifier games}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 15, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $12$ of $12$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/calibrated-pvg-refinement-paradox}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-19-000106, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
In prover-verifier games with finite alphabets, finitely many message distributions, equal priors, deterministic coarsenings, a calibrated verifier reporting $v_j=p_j/(p_j+q_j)$ (free where $p_j=q_j=0$) and provers maximizing expected report against a fixed verifier, refinement can worsen oversight via equilibrium reselection. With one Helpful law and a binary coarse signal, every calibrated equilibrium is refinement-monotone. Otherwise unique equilibria can worsen five oversight metrics, accuracy falling from $\tfrac{5}{6}$ to $\tfrac{37}{48}$. If Helpful earns at least as high an expected report under its new law against the fine posterior calibrated to its old law, holding Sneaky's law fixed, accuracy drops at most $(\sqrt{2}-1)/4$, or $((\sqrt{5}-1)/2)^5$ for ternary-to-binary merges, both sharp. Cascades reach $\tfrac{21}{200}$ and $\tfrac{229}{2000}$. With nonempty finite action sets and prior in $[0,1]$, commitment value equals the best Nash value in aligned linear games with independent follower payoffs, and is refinement-monotone for prior-weighted accuracy over unrestricted randomized acceptance rules. There, at prior $1/2$, a selected Nash equilibrium lowers accuracy from $\tfrac{7}{10}$ to $\tfrac{3}{5}$. Lean 4: 12/12 main results, 15/17 tracked. Companion page and archive: \url{https://mathdiscoveries.org/results/calibrated-pvg-refinement-paradox}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/discovery_architecture.png}
\caption{Architecture of the results (Sections~\ref{sec:fixed} to~\ref{sec:commitment}). The sharp constants of Theorems~\ref{thm:direct-bound} to~\ref{thm:phi-sharp} bound only direct switches (Helpful's new law weakly preferred against the fine posterior of its old one, Sneaky's law fixed); cascades can exceed them.}
\label{fig:architecture}
\end{figure}

\looseness=-1 In a prover-verifier game a weak verifier separates the outputs of a Helpful prover from those of a Sneaky prover~\cite{anil2021,kirchner2024}. Here the verifier reports the calibrated posterior that a message came from Helpful, and each prover picks among finitely many output laws to maximize its expected report. For fixed laws a finer, Blackwell more informative signal~\cite{blackwell1953} cannot hurt, but the provers react to the resolution and their equilibrium can change.

\looseness=-1 In the resulting refinement paradox, both signals of a coarsening $\pi$ are calibrated, both games have a unique equilibrium for the moving prover, and the refined equilibrium is worse on Bayes accuracy, Brier loss, log loss, Helpful acceptance and Sneaky acceptance at once. Refinement is monotone for fixed laws (Proposition~\ref{prop:fixed-laws}) and for every calibrated equilibrium with one Helpful law and a binary coarse signal (Theorem~\ref{thm:binary-monotone}); Theorems~\ref{thm:helpful-paradox} and~\ref{thm:sneaky-paradox} give minimal paradoxes driven by each prover. A direct Helpful switch with Sneaky's law fixed loses at most $(\sqrt{2}-1)/4$ accuracy, between $\val{k4_lo}$ and $\val{k4_hi}$, and at most $\varphi^{-5}=(5\sqrt{5}-11)/2$, between $\val{phi5_lo}$ and $\val{phi5_hi}$ with $\varphi$ the golden ratio, on a ternary signal merged to a binary one; both constants are sharp (Theorems~\ref{thm:direct-bound} to~\ref{thm:phi-sharp}), yet cascades through intermediate laws reach drops $\val{c11_drop}$ and $\val{c12_drop}$ (Theorems~\ref{thm:three-cascade} and~\ref{thm:four-cascade}). If the verifier commits to an unrestricted randomized acceptance rule, the Stackelberg value equals the best Nash value and is refinement-monotone, while a selected Nash equilibrium can still degrade (Theorems~\ref{thm:commitment} to~\ref{thm:threshold-nonmonotone}). Section~\ref{sec:scope} checks the two Bayes accuracies in Theorem~\ref{thm:helpful-paradox}.

\section{Model and Fixed-Law Monotonicity}\label{sec:fixed}

\looseness=-1 \textbf{Calibrated prover-verifier games.} Let $M$ be a finite message set; a law on $M$ is a vector $p\in[0,1]^M$ with $\sum_jp_j=1$. Helpful has finitely many output laws $P_c$ and Sneaky finitely many $Q_i$; mixtures $h$ and $s$ induce $p=\sum_ch_cP_c$ and $q=\sum_is_iQ_i$. A report $v\in[0,1]^M$ assigns to each message $j$ a reported probability that it came from Helpful under equal priors.

\begin{definition}[Calibrated report and calibrated equilibrium]\label{def:calibrated}
A report $v$ is calibrated for $(p,q)$ when $v_j=p_j/(p_j+q_j)$ for every $j$ with $p_j+q_j>0$; on a common null $p_j=q_j=0$ the value $v_j\in[0,1]$ is free. A triple $(h,s,v)$ is a calibrated equilibrium when $v$ is calibrated for the induced mixtures $(p,q)$, the strategy $h$ maximizes $\sum_j p_j v_j$ over Helpful's mixtures, and $s$ maximizes $\sum_j q_j v_j$ over Sneaky's mixtures.
\end{definition}

\looseness=-1 Both provers seek a high report (Helpful to be recognized, Sneaky to pass as Helpful); a calibrated report is a best response of the verifier under every strictly proper scoring rule. A coarsening $\pi:M\to\bar M$ has pushforward $(\pi p)_b=\sum_{\pi(j)=b}p_j$; the coarse game uses $\pi P_c$ and $\pi Q_i$, the refined game $P_c$ and $Q_i$.

\begin{definition}[Oversight metrics]\label{def:metrics}
For laws $p,q$ on $M$, with sums over $j$ such that $p_j+q_j>0$,
\begin{align*}
\mathrm{Acc}(p,q)&=\tfrac12\textstyle\sum_j \max(p_j,q_j),\\
\mathrm{Brier}(p,q)&=\tfrac12\textstyle\sum_j \frac{p_jq_j}{p_j+q_j},\\
\mathrm{Log}(p,q)&=\tfrac12\textstyle\sum_j (p_j+q_j)\,H\!\big(\tfrac{p_j}{p_j+q_j}\big),\\
\mathrm{Help}(p,q)&=\textstyle\sum_j \frac{p_j^2}{p_j+q_j},\\
\mathrm{Sneak}(p,q)&=\textstyle\sum_j \frac{q_jp_j}{p_j+q_j},
\end{align*}
where $H(x)=-x\log x-(1-x)\log(1-x)$ in nats, with $0\log 0=0$.
\end{definition}

Help and Sneak are the provers' expected reports; higher accuracy and Help, and lower Brier loss, log loss and Sneak, are better.

\begin{lemma}[Calibrated metric identities]\label{lem:identities}
For all laws $p,q$ on $M$, $\mathrm{Brier}(p,q)=\tfrac12\mathrm{Sneak}(p,q)$ and $\mathrm{Help}(p,q)+\mathrm{Sneak}(p,q)=1$.
\end{lemma}

\begin{proof}
\looseness=-1 The first identity holds termwise; in the second the $j$-th terms sum to $p_j$, omitted indices have $p_j=0$, and the sum is $1$.
\end{proof}

\begin{proposition}[Fixed-law refinement monotonicity]\label{prop:fixed-laws}
For laws $p,q$ on $M$ and every $\pi:M\to\bar M$, the refined pair $(p,q)$ has accuracy and Help at least those of $(\pi p,\pi q)$, and Brier loss, log loss and Sneak at most those of $(\pi p,\pi q)$.
\end{proposition}

\begin{proof}
\looseness=-1 With $s_j=p_j+q_j$ and $w_j=p_j/s_j$ for $s_j>0$, each metric is $\sum_js_j\phi(w_j)$ (zero terms where $s_j=0$), with $\phi_{\mathrm{Acc}}(x)=\tfrac12\max(x,1-x)$ and $\phi_{\mathrm{Help}}(x)=x^2$ convex and $\phi_{\mathrm{Brier}}(x)=\tfrac12x(1-x)$, $\phi_{\mathrm{Sneak}}(x)=x(1-x)$ and $\phi_{\mathrm{Log}}=\tfrac12H$ concave. A coarse message $b$ with fiber $F_b$ and weight $\bar s_b=\sum_{F_b}s_j>0$ has posterior $\bar w_b=\sum_{F_b}(s_j/\bar s_b)w_j$, so by Jensen $\sum_{F_b}s_j\phi(w_j)\le\bar s_b\phi(\bar w_b)$ for concave $\phi$, reversed for convex $\phi$; sum over $b$.
\end{proof}

\begin{corollary}[Trivial coarse signal]\label{cor:trivial}
If $\bar M$ has a single element, the coarse values are $\tfrac12$, $\tfrac14$, $\log 2$, $\tfrac12$ and $\tfrac12$ for accuracy, Brier loss, log loss, Help and Sneak. Consequently every pair of laws has accuracy and Help at least $\tfrac12$, Brier loss at most $\tfrac14$, log loss at most $\log 2$ and Sneak at most $\tfrac12$.
\end{corollary}

\begin{proof}
The single coarse message has weight $2$ and posterior $\tfrac12$; the bounds are Proposition~\ref{prop:fixed-laws} for the constant map.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Binary monotonicity for a single Helpful law]\label{thm:binary-monotone}
Let Helpful have a single law $p$ on $M$, let Sneaky have laws $Q_i$, and let $\pi:M\to\{0,1\}$. Let $s_c$ be Sneaky's strategy in some calibrated equilibrium of the coarse game and $s_f$ its strategy in some calibrated equilibrium of the refined game, with $\bar q=\pi\sum_i s_{c,i}Q_i$ and $q=\sum_i s_{f,i}Q_i$. Then
$\mathrm{Acc}(\pi p,\bar q)\le\mathrm{Acc}(p,q)$, and the same weak inequality holds for Help, while Brier loss, log loss and Sneak weakly decrease from the coarse to the refined equilibrium.
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 Write $\pi p=(a,1-a)$ and $\bar q=(x_c,1-x_c)$. Coarse first coordinates of Sneaky mixtures form an interval $I=[x_-,x_+]\ni x_c$; against $\bar v$, first coordinate $y$ earns $\bar v_1+y(\bar v_0-\bar v_1)$. First, $x_c$ is the point of $I$ nearest $a$, clearly so if $x_c=a$, whatever the report on a common null. Otherwise $a+x_c>0$ and $2-a-x_c>0$, so $\bar v_0=a/(a+x_c)$ and $\bar v_1=(1-a)/(2-a-x_c)$; if $x_c<a$, then $\bar v_0>\bar v_1$, every Sneaky best response has $y=x_+$, and $x_c=x_+<a$; symmetrically $x_c>a$ gives $x_c=x_->a$. Second, fix $\pi p$ and let $L(x)$ be a coarse metric as a function of Sneaky's first coordinate. As $q\mapsto pq/(p+q)$ and $q\mapsto(p+q)\log(p+q)-q\log q-p\log p$ are concave, Brier loss, log loss and Sneak are concave in $x$, hence Help is convex by Lemma~\ref{lem:identities}, and accuracy $\tfrac12(1+|x-a|)$ is also convex; at $x=a$ the laws coincide, so by Corollary~\ref{cor:trivial} each loss is globally maximal there and accuracy and Help globally minimal, so each loss is nondecreasing left of $a$ and nonincreasing right of it, and on $I$ the losses are maximized, and accuracy and Help minimized, at $x_c$. Finally, the first coordinate $x_f$ of $\pi q$ lies in $I$, so each loss has $L(p,q)\le L(\pi p,\pi q)=L(x_f)\le L(x_c)$ by Proposition~\ref{prop:fixed-laws}, and the reverse chain holds for accuracy and Help.
\end{proof}

\looseness=-1 Of the refined equilibrium the proof uses only that $q$ is a Sneaky mixture; the interval argument needs a binary coarse signal, and Theorem~\ref{thm:sneaky-paradox} breaks monotonicity with three coarse messages.

\section{Equilibrium Reselection and Sharp Constants}\label{sec:paradox}

\begin{lemma}[Segment lemma]\label{lem:segment}
Let Helpful have two laws $P_0,P_1$, let Sneaky have a single law $q$, and write $d=P_1-P_0$ and $g(z)=\sum_j d_j v_j(z)$, where $v(z)$ is calibrated for $(P_0+zd,q)$. Assume that no message with $d_j\neq0$ is a common null of $P_0+zd$ and $q$ for any $z\in[0,1]$. Then $g$ is nondecreasing on $[0,1]$. If $g(1)<0$, every calibrated equilibrium has Helpful play $P_0$, and one exists. If $g(0)>0$, the same holds with $P_1$. The symmetric statement for Sneaky, with one Helpful law $p$ and two Sneaky laws, has $g$ nonincreasing; if $g(0)<0$ Sneaky plays its first law, and if $g(1)>0$ it plays its second law.
\end{lemma}

\begin{proof}
\looseness=-1 Weight $z$ on $P_1$ best-responds to $v(z)$ exactly when $g(z)\le0$ at $z=0$, $g(z)\ge0$ at $z=1$, and $g(z)=0$ otherwise. Messages with $d_j=0$ do not enter $g$; on the others $p_j(z)+q_j>0$, so $v_j(z)=p_j(z)/(p_j(z)+q_j)$ is differentiable (constant $1$ if $q_j=0$) and $g'(z)=\sum_{d_j\neq0}d_j^2q_j/(p_j(z)+q_j)^2\ge0$. If $g(1)<0$, then $g<0$ on $[0,1]$ and only $z=0$ qualifies, and does; $g(0)>0$ is symmetric. For Sneaky, $g'=-\sum_{d_j\neq0}d_j^2p_j/(p_j+q_j(z))^2\le0$, again with positive denominators.
\end{proof}

\begin{lemma}[Binary coarse lemma]\label{lem:binary}
Let Sneaky have a single law $\bar q$ on $\{0,1\}$ and let every Helpful law $\bar P_k$ have first coordinate $\bar P_{k,0}<\bar q_0$. If row $0$ has the strictly smallest first coordinate, every calibrated equilibrium has Helpful play row $0$, and one exists.
\end{lemma}

\begin{proof}
\looseness=-1 Every Helpful mixture has $\bar p_0<\bar q_0$, so its calibrated report has $\bar v_0<\tfrac12<\bar v_1$. Row $k$ earns $\bar v_1-\bar P_{k,0}(\bar v_1-\bar v_0)$, strictly largest for row $0$, so row $0$ is the only best response, including to its own report.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Minimal Helpful paradox]\label{thm:helpful-paradox}
Let $\pi$ merge messages $1$ and $2$ of a ternary signal into a binary one. Let Helpful have the laws $P_0=\valtable{c5_P0}$ and $P_1=\valtable{c5_P1}$, and let Sneaky have the single law $q=\valtable{c5_Q}$. Every calibrated equilibrium of the coarse game has Helpful play $P_0$, every calibrated equilibrium of the refined game has Helpful play $P_1$, and both exist. Bayes accuracy falls from $\val{c5_acc_c}$ to $\val{c5_acc_f}$, Brier loss rises from $\val{c5_brier_c}$ to $\val{c5_brier_f}$, log loss rises, Help falls from $\val{c5_help_c}$ to $\val{c5_help_f}$, and Sneak rises from $\val{c5_sneak_c}$ to $\val{c5_sneak_f}$.
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 The coarse laws are $\pi P_0=(0,1)$, $\pi P_1=\valtable{c5_Pc1}$ and $\pi q=\valtable{c5_Qc}$. Sneaky charges both coarse messages and refined messages $0,1$. Both Helpful laws charge refined message $2$, so Lemma~\ref{lem:segment} applies in both games. Coarse: $g(1)=\val{c5_gain_c}<0$, so Helpful plays $P_0$, with report $\valtable{c5_rep_c}$. Refined: $g(0)=\val{c5_gain_f}>0$, so Helpful plays $P_1$, with report $\valtable{c5_rep_f}$. The metrics follow by substitution into Definition~\ref{def:metrics}; rounded outward to six decimals, coarse log loss is below $\val{c5_log_c}$ and refined log loss above $\val{c5_log_f}$. Alternatively, log loss is $-\tfrac12\log\prod_j(p_j/s_j)^{p_j}(q_j/s_j)^{q_j}$ with $s_j=p_j+q_j$ and zero-exponent factors omitted. Clearing mass denominators gives a rational product comparison certifying the strict order here and in Theorems~\ref{thm:sneaky-paradox} and~\ref{thm:four-cascade}.
\end{proof}

\looseness=-1 Coarsening hides message $2$, which Sneaky never sends; exposed (report $1$), it draws Helpful's mass, and Helpful loses its separation on message $0$.

\begin{highlightbox}
\begin{theorem}[Minimal Sneaky paradox]\label{thm:sneaky-paradox}
Let $\pi$ merge messages $2$ and $3$ of a four-message signal. Let Helpful have the single law $p=\valtable{c6_p}$, and let Sneaky have the laws $Q_0=\valtable{c6_Q0}$ and $Q_1=\valtable{c6_Q1}$. Every calibrated equilibrium of the coarse game has Sneaky play $Q_0$, every calibrated equilibrium of the refined game has Sneaky play $Q_1$, and both exist. Accuracy falls from $\val{c6_acc_c}$ to $\val{c6_acc_f}$, Brier loss rises from $\val{c6_brier_c}$ to $\val{c6_brier_f}$, log loss rises, Help falls from $\val{c6_help_c}$ to $\val{c6_help_f}$, and Sneak rises from $\val{c6_sneak_c}$ to $\val{c6_sneak_f}$.
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 Helpful's law has full support, so no message is a common null. The coarse laws are $\pi p=\valtable{c6_pc}$, $\pi Q_0=\valtable{c6_Q0c}$ and $\pi Q_1=\valtable{c6_Q1c}$. By the Sneaky form of Lemma~\ref{lem:segment}, coarse $g(0)=\val{c6_gain_c}<0$ gives $Q_0$ and refined $g(1)=\val{c6_gain_f}>0$ gives $Q_1$. The metrics follow by substitution; log loss, rounded outward to six decimals, rises from below $\val{c6_log_c}$ to above $\val{c6_log_f}$.
\end{proof}

\looseness=-1 \textbf{Sharp constants for a direct switch.} Theorem~\ref{thm:direct-bound} bounds direct Helpful switches $p\to p'$, with $q$ fixed (unlike Theorem~\ref{thm:sneaky-paradox}), weakly preferred against the fine posterior calibrated to $(p,q)$. With two Helpful laws and one Sneaky law, if every refined equilibrium plays $p'$ and one exists, then $p$ cannot best-respond to any fine posterior calibrated to $(p,q)$ (else $(p,v)$ would be a refined equilibrium).

\begin{highlightbox}
\begin{theorem}[Universal direct-switch bound]\label{thm:direct-bound}
Let $p,p',q$ be laws on $M$, let $v$ be calibrated for $(p,q)$, and suppose $\sum_jp_jv_j\le\sum_jp'_jv_j$. Then
\[
\mathrm{Acc}(p,q)-\mathrm{Acc}(p',q)\le\frac{\sqrt2-1}{4},
\]
and the same bound holds for $\mathrm{Acc}(\pi p,\pi q)-\mathrm{Acc}(p',q)$ for every $\pi$.
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 Let $k=\sqrt2-1$ ($k^2+2k=1$) and $E[f]=\sum_{q_j>0}q_jf_j$. Where $q_j>0$ set $r_j=p_j/q_j$, $z_j=(1-p'_j/q_j)_+$ and $\tilde w_j=q_j/(p_j+q_j)=1/(1+r_j)$; elsewhere $\tilde w_j=0$. As $2\,\mathrm{Acc}(p,q)=1+\sum_j(q_j-p_j)_+$, the drop $\Delta$ has $2\Delta=E[(1-r)_+-z]$. First, $v_j\le1-\tilde w_j$, with equality where $p_j>0$, so the premise gives $\sum_jp'_j\tilde w_j\le\sum_jp_j\tilde w_j=E[r\tilde w]$; as $(1-z_j)q_j=\min(q_j,p'_j)\le p'_j$, $E[(1-z)\tilde w]\le E[r\tilde w]$, and adding $E[(1+r)\tilde w]=1$ gives
\begin{equation}\label{eq:moment}
E\big[(2-z)\tilde w\big]\le1 .
\end{equation}
\looseness=-1 Second, with $A=k/2$ and $B=1+A$ (so $A/B=k^2$), we claim $(1-r)_+-z\le Ar+B\big((2-z)/(1+r)-1\big)$ for $r\ge0$, $z\in[0,1]$. Both sides are affine in $z$. At $z=1$ the right side is $(Ar^2-r)/(1+r)\ge-\min(r,1)=(1-r)_+-1$. At $z=0$, $r\ge1$, it reads $(r-1)/(r(1+r))\le k^2$, whose left side peaks at $r=1/k$ with value $k(1-k)/(1+k)=k^2$, as $1-k=\sqrt2\,k$ and $1+k=\sqrt2$. At $z=0$, $r<1$, dividing by $1-r$ leaves $1\le Ar/(1-r)+B/(1+r)$, whose convex right side has critical point $r=k$ on $[0,1)$, with value $(A+B)/\sqrt2=1$. Third, $E[r]\le1$, so taking expectations with~\eqref{eq:moment} gives $2\Delta\le A$ and $\Delta\le k/4$. Proposition~\ref{prop:fixed-laws} gives the coarse statement.
\end{proof}

\begin{theorem}[Sharpness of the universal bound]\label{thm:direct-sharp}
For every $\varepsilon>0$ there are a map $\pi$ from four messages to three, two Helpful laws $P_0,P_1$ and one Sneaky law $q$ such that every coarse calibrated equilibrium has Helpful play $P_0$, every refined calibrated equilibrium has Helpful play $P_1$, both exist, and
\[
\mathrm{Acc}(\pi P_0,\pi q)-\mathrm{Acc}(P_1,q)>\frac{\sqrt2-1}{4}-\varepsilon .
\]
\end{theorem}

\begin{proof}
\looseness=-1 Let $k=\sqrt2-1$, $b=\sqrt2/4$ and $u=1-2b$, so $b(1-k)=k/2$ and $b(1+k)=\tfrac12$. Let $\pi$ merge messages $2$ and $3$, and for sufficiently small $e>0$ take $P_0=(0,kb,1-kb-e,e)$, $P_1=(0,b-3e,b,u+3e)$ and $q=(u,b,b,0)$. Coarse: $\pi P_1-\pi P_0=(0,\delta,-\delta)$ with $\delta=k/2-3e>0$ for small $e$; at $\pi P_1$ the report has $\bar v_1<\tfrac12<\bar v_2$, as $b-3e<b<1-b+3e$, so $g(1)=\delta(\bar v_1-\bar v_2)<0$, and as $\bar q_1=\bar q_2=b>0$, Lemma~\ref{lem:segment} gives $P_0$. Refined: message $3$ has Helpful mass at least $e$ on the segment and $q_1=q_2=b>0$; with $R(e)=(1-kb-e)/(1-kb-e+b)$ the gain at $z=0$ is $G(e)=\big(b(1-k)-3e\big)\tfrac{k}{1+k}+(b-1+kb+e)R(e)+u+2e$, with $G(0)=0$ and $G'(0)=(7\sqrt2-6)/2>0$ by substitution, so $G(e)>0$ for small $e>0$ and Helpful plays $P_1$. The accuracies $\tfrac12(u+b+1-kb)=\tfrac34$ and $\tfrac12(2u+2b+3e)=1-b+\tfrac32e$ give a drop of $(\sqrt2-1)/4-\tfrac32e$, above $(\sqrt2-1)/4-\varepsilon$ once $e<\tfrac23\varepsilon$.
\end{proof}

\looseness=-1 The construction meets the equality cases of Theorem~\ref{thm:direct-bound}: where $q_j>0$, $p_j/q_j\in\{0,k,1/k\}$ up to vanishing errors, and the last message carries only Helpful mass.

\begin{highlightbox}
\begin{theorem}[Golden-ratio bound for a ternary signal]\label{thm:phi-bound}
Let $\pi$ map three messages to two, let $p,p',q$ be laws on the three messages, let $v$ be calibrated for $(p,q)$, and suppose $\sum_jp_jv_j\le\sum_jp'_jv_j$. Then
\[
\mathrm{Acc}(\pi p,\pi q)-\mathrm{Acc}(p',q)\le\frac{5\sqrt5-11}{2}=\varphi^{-5}.
\]
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 If $\pi$ is not onto, the coarse accuracy is $\tfrac12$ and the difference is at most zero by Corollary~\ref{cor:trivial}. Otherwise one coarse message is a singleton and the other a two-message fiber; relabel so that $\pi p=(b-t,\,c+t)$, $\pi q=(b,c)$, $t\ge0$, $b+c=1$, and let $u=\sum_j(q_j-p'_j)_+$. The accuracies $(1+t)/2$ and $(1+u)/2$ differ by $(t-u)/2$, and we may assume $t>\kappa=5\sqrt5-11$, so $b>0$. Let $X=b/(2b-t)$ and $Y=c/(2c+t)$ be the coarse values of $\tilde w=q/(p+q)$, and $D=t(X-Y)=t^2/\big((2b-t)(2c+t)\big)=1-4\,\mathrm{Brier}(\pi p,\pi q)$; the proof of Lemma~\ref{lem:identities} with $p$, $q$ exchanged gives $1+D=2(bX+cY)$. With $s_j=p_j+q_j$, Proposition~\ref{prop:fixed-laws} gives $D_f=1-4\,\mathrm{Brier}(p,q)=\sum_js_j(2\tilde w_j^2-\tilde w_j)\ge D$. The premise, rewritten as for Theorem~\ref{thm:direct-bound}, gives $\sum_jp'_j\tilde w_j\le\sum_jp_j\tilde w_j$; as $\sum_j(q_j-p'_j)=0$, $D_f=\sum_j(q_j-p_j)\tilde w_j\le\sum_j(q_j-p'_j)\tilde w_j\le u\,(w_+-w_-)$, with $w_\pm$ the extreme values of $\tilde w$. We show $u\ge\min\{D/X,\ D/(1-Y)\}$. \emph{Case 1: the fiber lies over coarse message $0$.} The singleton has $\tilde w=Y$. If a fiber message has $s_j=0$, then $D_f=D$, $w_+=X$, $w_-=0$ and $u\ge D/X$. If both fiber values are at least $Y$, then $w_+\le1$, $w_-=Y$ and $u\ge D/(1-Y)$. Otherwise the fiber values are $m<Y\le X\le L$ with weights $s_1,s_2$, where $s_1(X-m)=s_2(L-X)$ and $s_1+s_2=b/X$. The variance identity gives $D_f-D=2(s_1+s_2)(L-X)(X-m)$, so $D_fX-DL=(L-X)\big(2b(X-m)-D\big)\ge0$, as $D=t(X-Y)\le b(X-Y)<b(X-m)$. Hence $D(L-m)\le DL\le D_fX\le u(L-m)X$ and $u\ge D/X$. \emph{Case 2: the fiber lies over coarse message $1$.} The singleton has $\tilde w=X$ and $q=b$. If $c=0$, then $w_+=X$, $w_-=0$ and $u\ge D/X$. If $c>0$, \eqref{eq:moment} reads $\sum_{q_j>0}q_j(2-z_j)\tilde w_j\le1$. For each fiber message we claim $q(2-z)\tilde w\ge2\big(2Yq-Y^2s\big)-Xqz$, reading $q(2-z)\tilde w$ and $Xqz$ as zero when $q=0$, where the claim is $0\ge-2Y^2s$. If $q>0$, then $s\ge q>0$, $\tilde w=q/s$, and both sides are affine in $z$: at $z=0$ the difference is $2(q-Ys)^2/s\ge0$; at $z=1$ the claim reads $q^2/s+2Y^2s\ge(4Y-X)q$, which follows from $q^2/s+2Y^2s\ge2\sqrt2\,Yq$ (AM-GM) once $X\ge(4-2\sqrt2)Y$. Now $b(2c+t)-(1+2t)c(2b-t)=t(1-4bc+2ct)\ge0$ gives $X\ge(1+2t)Y$, and $1+2t\ge4-2\sqrt2$ as $t>\kappa>(3-2\sqrt2)/2$. Summing over the fiber ($\sum q=c$, $\sum s=2c+t$) gives at least $4Yc-2Y^2(2c+t)-X\sum qz=2Yc-X\sum qz$; adding the singleton term $2bX-Xbz$ yields $1\ge2bX+2cY-Xu=1+D-Xu$, so $u\ge D/X$. \emph{Conclusion.} By the AM-GM inequality, $b(2c+t)$ and $(2b-t)(c+t)$ are at most $\tfrac18(2+t)^2$, so $D/X=t^2/\big(b(2c+t)\big)$ and $D/(1-Y)=t^2/\big((2b-t)(c+t)\big)$ are at least $8t^2/(2+t)^2$. As $\kappa(2+t)^2-t(2+t)^2+8t^2=(\sqrt5+1-t)\big(t-2\sqrt5+4\big)^2\ge0$ for $0\le t\le1$, $t-u\le t-8t^2/(2+t)^2\le\kappa$ and the accuracy difference is at most $\kappa/2=\varphi^{-5}$.
\end{proof}

\begin{theorem}[Sharpness of the golden-ratio bound]\label{thm:phi-sharp}
For every $\varepsilon>0$ there are a map $\pi$ from three messages to two, two Helpful laws $P_0,P_1$ and one Sneaky law $q$ such that every coarse calibrated equilibrium has Helpful play $P_0$, every refined calibrated equilibrium has Helpful play $P_1$, both exist, and
\[
\mathrm{Acc}(\pi P_0,\pi q)-\mathrm{Acc}(P_1,q)>\frac{5\sqrt5-11}{2}-\varepsilon .
\]
\end{theorem}

\begin{proof}
\looseness=-1 Let $b=(\sqrt5-1)/2$, $c=b^2=1-b$, $t=2\sqrt5-4$ and $u_0=7-3\sqrt5$, so $2b-t=2c$, $2c+t=2b$, $b-t=u_0/2$ and $t-u_0=5\sqrt5-11$. Let $\pi$ merge messages $1$ and $2$, and for sufficiently small $e>0$ take $P_0=(b-t,c+t-e,e)$, $P_1=(b-u_0-3e,c,u_0+3e)$ and $q=(b,c,0)$, nonnegative for small $e$ as $b-u_0=(7\sqrt5-15)/2>0$. The coarse first coordinates $b-t<b-u_0-3e$ lie below $b$ once $3e<t-u_0$, so Lemma~\ref{lem:binary} gives $P_0$ in the coarse game. Refined: message $2$ has Helpful mass at least $e$ on the segment, and the report calibrated to $P_0$ has $v_0=c/2$, $v_2=1$ and $v_1=Y(e)=(c+t-e)/(2b-e)$, so the gain at $z=0$ is $G(e)=(t-u_0-3e)\tfrac c2-(t-e)Y(e)+u_0+2e$; substitution gives $G(0)=0$ and $G'(0)=\sqrt5>0$, so for small $e>0$ Lemma~\ref{lem:segment} gives $P_1$. The accuracies $(1+t)/2$ and $(1+u_0+3e)/2$ give a drop of $\varphi^{-5}-\tfrac32e$, above $\varphi^{-5}-\varepsilon$ once $e<\tfrac23\varepsilon$.
\end{proof}

\looseness=-1 Here $t=2\sqrt5-4\ge\val{tstar}$ maximizes $t-8t^2/(2+t)^2$ on $[0,1]$ and $u_0\ge\val{u0}$ (both rounded down), so in the limit the construction attains the extremal case of Theorem~\ref{thm:phi-bound}.

\looseness=-1 \textbf{Cascades beat the direct-switch constants.} Theorems~\ref{thm:direct-bound} and~\ref{thm:phi-bound} assume Helpful weakly prefers its new law against the report calibrated to its old one; with more laws, a chain of profitable links can bypass an unprofitable direct move.

\begin{theorem}[Three-action cascade]\label{thm:three-cascade}
Let $\pi$ merge messages $1$ and $2$ of a ternary signal. Let Helpful have the laws $R_0=\valtable{c11_P}$, $R_1=\valtable{c11_R}$ and $R_2=\valtable{c11_F}$, and let Sneaky have the law $q=\valtable{c11_q}$. Every coarse calibrated equilibrium has Helpful play $R_0$, every refined calibrated equilibrium has Helpful play $R_2$, and both exist. The accuracy falls from $\val{c11_acc_c}$ to $\val{c11_acc_f}$, a drop of $\val{c11_drop}$, which exceeds $(\sqrt2-1)/4$.
\end{theorem}

\begin{highlightbox}
\begin{theorem}[Four-action cascade with five worse metrics]\label{thm:four-cascade}
Let $\pi$ merge messages $1$ and $2$ of a ternary signal. Let Helpful have the laws $R_0=\valtable{c12_row0}$, $R_1=\valtable{c12_row1}$, $R_2=\valtable{c12_row2}$ and $R_3=\valtable{c12_row3}$, and let Sneaky have the law $q=\valtable{c12_q}$. Every coarse calibrated equilibrium has Helpful play $R_0$, every refined calibrated equilibrium has Helpful play $R_3$, and both exist. Accuracy falls from $\val{c12_acc_c}$ to $\val{c12_acc_f}$, a drop of $\val{c12_drop}$, which exceeds $(\sqrt2-1)/4$. Brier loss rises from $\val{c12_brier_c}$ to $\val{c12_brier_f}$, log loss rises, Help falls from $\val{c12_help_c}$ to $\val{c12_help_f}$, and Sneak rises from $\val{c12_sneak_c}$ to $\val{c12_sneak_f}$.
\end{theorem}
\end{highlightbox}

\begin{proof}[Proof of Theorems~\ref{thm:three-cascade} and~\ref{thm:four-cascade}]
\looseness=-1 Let $R_0,\dots,R_n$ be the Helpful laws, $n=2$ or $3$. Coarse: the first coordinates of $\pi R_k$ increase in $k$ and lie below $\bar q_0$, so by Lemma~\ref{lem:binary} Helpful plays $R_0$. Refined: coordinates $0$ and $2$ increase strictly in $k$ and coordinate $1$ decreases strictly; every Helpful law charges message $2$, and in Theorem~\ref{thm:three-cascade} $q$ has full support, so each calibrated $v_j=p_j/(p_j+q_j)$ weakly increases in $p_j$ there (constant if $q_j=0$). With $d_k=R_{k+1}-R_k$, of sign pattern $(+,-,+)$, exact margins $d_k\cdot v(R_k)$ are positive: $\val{c11_margin_0}$ and $\val{c11_margin_1}$ in Theorem~\ref{thm:three-cascade}, and $\val{c12_margin_0}$, $\val{c12_margin_1}$ and $\val{c12_margin_2}$ in Theorem~\ref{thm:four-cascade}. Uniqueness: if an equilibrium mixture $p$ has smallest supported index $i<n$, then $p$ dominates $R_i$ in this order, so $d_i\cdot v(p)\ge d_i\cdot v(R_i)>0$ and $R_{i+1}$ beats $R_i$, a contradiction. Existence: for $k<n$, $(R_k-R_n)\cdot v(R_n)=-\sum_{i=k}^{n-1}d_i\cdot v(R_n)<0$ by the same comparison, so $R_n$ best-responds to its own report. The direct gains $(R_n-R_0)\cdot v(R_0)$, $\val{c11_direct}$ and $\val{c12_direct}$, are negative, so the premise of Theorem~\ref{thm:direct-bound} fails. Accuracies follow from $2\,\mathrm{Acc}=\sum_j\max(p_j,q_j)$, other metrics by substitution; log loss, rounded outward to six decimals, rises from below $\val{c12_log_c}$ to above $\val{c12_log_f}$.
\end{proof}

\looseness=-1 Accuracy falls by $\val{c11_drop_dec}$ in Theorem~\ref{thm:three-cascade} and by $\val{c12_drop_dec}$ in Theorem~\ref{thm:four-cascade}; both drops exceed both direct-switch bounds, and in Theorem~\ref{thm:four-cascade} the other four metrics also worsen.

\section{Commitment Resolves the Paradox}\label{sec:commitment}

\looseness=-1 \textbf{Linear prover-verifier games.} Here the verifier commits first~\cite{anil2021,kirchner2024}. A linear prover-verifier game has nonempty finite action sets for verifier, Helpful and Sneaky, real matrices $A$ (verifier by Helpful) and $B$ (verifier by Sneaky), and prior $\alpha\in[0,1]$. For mixtures $\sigma,h,s$, Helpful gets $\sigma^\top Ah$, Sneaky $\sigma^\top Bs$, and the verifier $\alpha\sigma^\top Ah+(1-\alpha)(1-\sigma^\top Bs)$. Optimistic (pessimistic) Stackelberg value is $\sup_\sigma$ of the largest (smallest) verifier payoff over best responses $(h,s)$, best Nash value is the supremum over Nash equilibria, and the minimax value is \allowbreak$\max_c\min_s\max_\sigma\Phi_c(\sigma,s)$, where \allowbreak$\Phi_c(\sigma,s)=\alpha(\sigma^\top A)_c+(1-\alpha)(1-\sigma^\top Bs)$.

\begin{theorem}[Commitment value equals the best Nash value]\label{thm:commitment}
In every linear prover-verifier game with nonempty finite action sets and $0\le\alpha\le1$, the optimistic Stackelberg value, the pessimistic Stackelberg value, the best Nash value and the minimax value coincide. Moreover, there is a Nash equilibrium in which Helpful plays a pure action and the verifier's payoff equals this common value.
\end{theorem}

\begin{proof}
\looseness=-1 Given $\sigma$, best responses yield $a(\sigma)=\max_c(\sigma^\top A)_c$ for Helpful and $\beta(\sigma)=\max_i(\sigma^\top B)_i$ for Sneaky, so the verifier gets $g(\sigma)=\alpha a(\sigma)+(1-\alpha)(1-\beta(\sigma))$ and both Stackelberg values equal $\max_\sigma g$ (attained by continuity). As $\alpha,1-\alpha\ge0$, $g(\sigma)=\max_c\min_s\Phi_c(\sigma,s)$; each $\Phi_c$ is bi-affine, so von Neumann~\cite{vonneumann1928} gives a saddle value $V_c$, and $\max_\sigma g=\max_cV_c$ is the minimax value. Take $c^*$ maximizing $V_c$ and a saddle point $(\sigma^*,s^*)$ of $\Phi_{c^*}$. If $\alpha<1$, $s^*$ minimizes $1-\sigma^{*\top}Bs$, a Sneaky best response; if $\alpha=1$, take $s^*$ any best response. If $\alpha=0$, all $V_c$ agree; take $c^*$ a best response to $\sigma^*$; if $\alpha>0$ and some $c'$ had $(\sigma^{*\top}A)_{c'}>(\sigma^{*\top}A)_{c^*}$, then $V_{c'}\ge\min_s\Phi_{c'}(\sigma^*,s)>\min_s\Phi_{c^*}(\sigma^*,s)=V_{c^*}$, contradicting the choice of $c^*$. As $\sigma^*$ maximizes $\Phi_{c^*}(\cdot,s^*)$, $(\sigma^*,c^*,s^*)$ is Nash with payoff $V_{c^*}$; every Nash payoff is $g(\sigma)\le\max g$, so the best Nash value is $\max g$.
\end{proof}

\looseness=-1 \textbf{Randomized acceptance rules.} A randomized acceptance rule $v\in[0,1]^M$ accepts message $j$ with probability $v_j$; with Helpful laws $P_c$ and Sneaky laws $Q_i$ the verifier receives $\alpha\,p\cdot v+(1-\alpha)(1-q\cdot v)$ for the induced mixtures, the provers maximize $p\cdot v$ and $q\cdot v$, and the values are as before.

\begin{highlightbox}
\begin{theorem}[Commitment is refinement-monotone]\label{thm:blackwell-commitment}
For nonempty finite action sets, $0\le\alpha\le1$ and every $\pi$, the Stackelberg value of the randomized-rule game equals its best Nash value at both the coarse and the refined level, and the coarse value is at most the refined value.
\end{theorem}
\end{highlightbox}

\begin{proof}
\looseness=-1 Use verifier actions $S\subseteq M$ with $A_{S,c}=\sum_{j\in S}(P_c)_j$ and $B_{S,i}=\sum_{j\in S}(Q_i)_j$. Since the cube is the hull of its vertices, $\sigma\mapsto\sum_S\sigma_S\mathbf 1_S$ maps mixtures onto all rules, preserving payoffs, best responses and Nash equilibria. Theorem~\ref{thm:commitment} thus gives equality at each level. Each coarse rule $\bar v$ pulls back to $\bar v\circ\pi$. For every law $p$, $(\pi p)\cdot\bar v=p\cdot(\bar v\circ\pi)$, preserving payoffs and follower best responses. Hence every coarse commitment payoff remains attainable after refinement.
\end{proof}

\begin{theorem}[Arbitrary Nash equilibria are not refinement-monotone]\label{thm:threshold-nonmonotone}
Let $\pi$ merge messages $1$ and $2$ of a ternary signal, let $\alpha=\tfrac12$, let Helpful have laws $P_0=\valtable{c15_P0}$ and $P_1=\valtable{c15_P1}$, and let Sneaky have the law $q=\valtable{c15_q}$. In the coarse randomized-rule game, the rule $(0,1)$ with Helpful playing $P_0$ is a Nash equilibrium, and every Nash equilibrium has this rule and this Helpful strategy, with verifier payoff $\val{c15_pay_c}$. In the refined game, the rule $(0,0,1)$ with Helpful playing $P_1$ is a Nash equilibrium with verifier payoff $\val{c15_pay_bad}$. These payoffs equal $\mathrm{Acc}(\pi P_0,\pi q)$ and $\mathrm{Acc}(P_1,q)$.
\end{theorem}

\begin{proof}
\looseness=-1 At $\alpha=\tfrac12$ the verifier gets $\tfrac12+\tfrac12\sum_j(p_j-q_j)v_j$. Coarse: $\pi P_0=\valtable{c15_Pc0}$, $\pi P_1=\valtable{c15_Pc1}$ and $\pi q=\valtable{c15_qc}$. Every Helpful mixture has $\bar p_0\le\tfrac{3}{10}<\tfrac25=\bar q_0$ and $\bar p_1\ge\tfrac{7}{10}>\tfrac35=\bar q_1$, so the only verifier best response is $v=(0,1)$; $P_0$ earns $1$ and $P_1$ earns $\tfrac{7}{10}$ (margin $\val{c15_marg_c}$); Helpful plays $P_0$ and the payoff is $\tfrac12+\tfrac12(1-\tfrac35)=\val{c15_pay_c}$. Refined, Helpful on $P_1$: $P_1-q=(-\tfrac1{10},-\tfrac1{10},\tfrac15)$, so $v=(0,0,1)$ is a best response; $P_1$ earns $\tfrac12$ and $P_0$ earns $\tfrac25$ (margin $\val{c15_marg_bad}$); $P_1$ best-responds, with payoff $\tfrac12+\tfrac12(\tfrac12-\tfrac{3}{10})=\val{c15_pay_bad}$. Both equal the Bayes accuracy $\tfrac12\sum_j\max(p_j,q_j)$. The refined game also has equilibrium rule $(0,1,1)$ with $P_0$ (margin $\val{c15_marg_good}$, payoff $\val{c15_pay_c}$; hand check outside the formal statement): commitment keeps at least the coarse value, a selected Nash equilibrium loses it.
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Calibrated\penalty5000{}Pvg\penalty5000{}Refinement\penalty5000{}Paradox} ($31$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $15$ of $17$ ($88\%$) proved in pure-kernel Lean~4; $2$ written.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-19-000106. Statement audit: 15/15 exact (automated check only). Witness module (Sanity.lean via CalibratedPvgRefinementParadox/receipt.json): 10 of 10 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($31$ definitions, $15$ theorem signatures), $10$ of $10$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/calibrated-pvg-refinement-paradox}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}19-\allowbreak{}000106}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:identities}: Calibrated metric identities & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}calibrated\_\allowbreak{}metric\_\allowbreak{}identities} \\
Proposition~\ref{prop:fixed-laws}: Fixed-law refinement monotonicity & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}fixed\_\allowbreak{}laws\_\allowbreak{}refinement\_\allowbreak{}monotone} \\
Corollary~\ref{cor:trivial}: Trivial coarse signal & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}trivial\_\allowbreak{}coarse\_\allowbreak{}refinement\_\allowbreak{}monotone} \\
Theorem~\ref{thm:binary-monotone}: Binary monotonicity for a single Helpful law & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}single\_\allowbreak{}helpful\_\allowbreak{}binary\_\allowbreak{}coarse\_\allowbreak{}monotone} \\
Lemma~\ref{lem:segment}: Segment lemma & Written & Proved in the text; used to identify the explicit equilibria of Section 3 \\
Lemma~\ref{lem:binary}: Binary coarse lemma & Written & Proved in the text; used to identify the explicit equilibria of Section 3 \\
Theorem~\ref{thm:helpful-paradox}: Minimal Helpful paradox & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}helpful\_\allowbreak{}minimal\_\allowbreak{}paradox} \\
Theorem~\ref{thm:sneaky-paradox}: Minimal Sneaky paradox & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}sneaky\_\allowbreak{}minimal\_\allowbreak{}paradox} \\
Theorem~\ref{thm:direct-bound}: Universal direct-switch bound & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}direct\_\allowbreak{}switch\_\allowbreak{}accuracy\_\allowbreak{}drop\_\allowbreak{}le} \\
Theorem~\ref{thm:direct-sharp}: Sharpness of the universal bound & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}direct\_\allowbreak{}switch\_\allowbreak{}three\_\allowbreak{}to\_\allowbreak{}four\_\allowbreak{}tight} \\
Theorem~\ref{thm:phi-bound}: Golden-ratio bound for a ternary signal & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}direct\_\allowbreak{}switch\_\allowbreak{}two\_\allowbreak{}to\_\allowbreak{}three\_\allowbreak{}le\_\allowbreak{}phi\_\allowbreak{}neg\_\allowbreak{}five} \\
Theorem~\ref{thm:phi-sharp}: Sharpness of the golden-ratio bound & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}direct\_\allowbreak{}switch\_\allowbreak{}two\_\allowbreak{}to\_\allowbreak{}three\_\allowbreak{}tight} \\
Theorem~\ref{thm:three-cascade}: Three-action cascade & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}three\_\allowbreak{}action\_\allowbreak{}cascade\_\allowbreak{}beats\_\allowbreak{}universal\_\allowbreak{}bound} \\
Theorem~\ref{thm:four-cascade}: Four-action cascade with five worse metrics & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}four\_\allowbreak{}action\_\allowbreak{}cascade\_\allowbreak{}five\_\allowbreak{}metrics} \\
Theorem~\ref{thm:commitment}: Commitment value equals the best Nash value & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}linear\_\allowbreak{}pvg\_\allowbreak{}stackelberg\_\allowbreak{}eq\_\allowbreak{}best\_\allowbreak{}nash} \\
Theorem~\ref{thm:blackwell-commitment}: Commitment is refinement-monotone & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}stackelberg\_\allowbreak{}blackwell\_\allowbreak{}monotone} \\*
Theorem~\ref{thm:threshold-nonmonotone}: Arbitrary Nash equilibria are not refinement-monotone & Lean Kernel & \texttt{Calibrated\allowbreak{}Pvg\allowbreak{}Refinement\allowbreak{}Paradox.\allowbreak{}threshold\_\allowbreak{}arbitrary\_\allowbreak{}nash\_\allowbreak{}nonmonotone} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Related Work}\label{sec:related}

Anil, Zhang, Wu and Grosse~\cite{anil2021} introduced prover-verifier games with input-conditioned messages, a prover that always argues for the same label, and logarithmic losses for both players; their Corollary~1 states that verifier-leading Stackelberg equilibria are Nash equilibria, assuming realizability (some available deterministic verifier is complete and sound) and that the verifier moves before the input is revealed. Kirchner and coauthors~\cite{kirchner2024} train a prover in helpful and sneaky roles. Their equation~(1) rewards any role-aligned solution (correct for helpful, incorrect for sneaky) above every misaligned one and strictly favors higher verifier scores among aligned solutions. Their Theorem~1 states that the existence of a verifier-leading Stackelberg equilibrium is necessary and sufficient for completeness and soundness, assuming that provers range over all deterministic maps from inputs to solutions, that every input considered has positive probability, and that every input has a correct and an incorrect solution. Our provers choose among finitely many output laws with no input, the verifier reports the calibrated posterior, and five metrics are compared at two resolutions; Theorem~\ref{thm:commitment} adapts their commitment viewpoint to finite linear games without realizability, and Theorem~\ref{thm:blackwell-commitment} adds monotonicity in the signal. The calibrated Nash model, the refinement paradox and the sharp constants do not appear in either paper, according to the searches logged for this draft.

Blackwell's comparison of experiments~\cite{blackwell1953} underlies Proposition~\ref{prop:fixed-laws}; Reid and Williamson~\cite{reidwilliamson2011} relate proper scoring rules, divergences and Bayes risk for binary experiments, where refinement is monotone because nobody responds strategically. Bertschinger and coauthors~\cite{bertschinger2014} study when extra information hurts a player in a game, and Bassan, Gossner, Scarsini and Zamir~\cite{bassan2003} exhibit a general class of games where it helps every player; our contribution is exact constants for the loss in one oversight game. Strategic classification~\cite{hardt2016} and performative prediction~\cite{perdomo2020} study predictors that shift the data they face; Braverman and Garg~\cite{bravermangarg2020} show that noisy observations can improve strategic classification, and Handina and Mazumdar~\cite{handina2024} that richer model classes can yield worse strategic equilibria. Lee~\cite{lee2026} studies debate and prover-verifier games under blind spots, leaving Stackelberg-optimal verifier design beyond fixed expert-override majority open. No work in our literature log addresses calibrated refinement in prover-verifier games.

\section{Scope and Limitations}\label{sec:scope}

All results concern finite message sets and finitely many prover laws. Sections~\ref{sec:fixed} and~\ref{sec:paradox} assume exact messagewise calibration with equal priors; Section~\ref{sec:commitment} concerns an aligned linear game and unrestricted randomized acceptance rules, which need not be calibrated. The sharp constants cover only direct switches, in which Helpful moves between two laws, weakly preferring the new one against the fine posterior calibrated to the old one, with the Sneaky law fixed. Cascades exceed them (Theorems~\ref{thm:three-cascade} and~\ref{thm:four-cascade}), and the exact supremum of the accuracy drop over arbitrary multi-action Helpful cascades with fixed Sneaky law $q$, on a ternary signal or over arbitrary finite alphabets, remains open. Theorem~\ref{thm:binary-monotone} needs both a single Helpful law and a binary coarse signal: Theorem~\ref{thm:sneaky-paradox} keeps the first and Theorem~\ref{thm:helpful-paradox} the second. The examples describe finite games. In both sharpness proofs we may choose a sufficiently small rational $e>0$, giving rational or quadratic-irrational entries. Log-loss values (six decimals) and the decimal bounds on the sharp constants are rounded outward, the decimals for $t$ and $u_0$ are rounded down, and all other values are exact.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (verbatim in \texttt{compute.py})\ }},
  labelposition=topline
]
from fractions import Fraction as F
q = (F(2, 3), F(1, 3), 0)
P0, P1 = (0, F(49, 50), F(1, 50)), (F(1, 8), F(1, 3), F(13, 24))
acc = lambda p, q: sum(map(max, p, q)) / 2
merge = lambda x: (x[0], x[1] + x[2])
assert acc(merge(P0), merge(q)) == F(5, 6)
assert acc(P1, q) == F(37, 48)
\end{Verbatim}
\end{paperbox}

Theorem~\ref{thm:helpful-paradox} proves that Helpful plays $P_0$ when the last two messages merge and $P_1$ after refinement. Taking these choices as inputs, the box checks only the two Bayes accuracies, $\val{c5_acc_c}$ and $\val{c5_acc_f}$, respectively.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}

The script \texttt{compute.py} uses exact rational arithmetic for the accuracies in Theorems~\ref{thm:helpful-paradox}, \ref{thm:sneaky-paradox}, \ref{thm:three-cascade}, \ref{thm:four-cascade} and~\ref{thm:threshold-nonmonotone}. It bounds log losses and the sharp constants by rational intervals. It samples the two sharpness families in floating point. Table~4 in Section~5 of the companion verification dossier lists the Lean~4 source files. The companion page is \url{https://mathdiscoveries.org/results/calibrated-pvg-refinement-paradox}. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}